\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,array,graphicx}
\usepackage{algorithm,algpseudocode}
\usepackage{tikz}
\usetikzlibrary{positioning,fit,arrows.meta,calc}
\definecolor{cutblue}{HTML}{174D73}
\definecolor{cutgreen}{HTML}{00675E}
\definecolor{cutred}{HTML}{A34220}
\usepackage[colorlinks=true,linkcolor=cutblue,citecolor=cutgreen,urlcolor=cutblue,
 bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\OO}{\widetilde O}
\newcommand{\E}{\mathbb{E}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\calA}{\mathcal A}
\newcommand{\calC}{\mathcal C}
\newcommand{\calL}{\mathcal L}
\newcommand{\calR}{\mathcal R}
\newcommand{\one}{\mathbf{1}}
\newcommand{\eqtag}[1]{\eqno\hbox{\normalfont\refstepcounter{equation}\label{#1}(\theequation)}}
\newcommand{\merge}{\mathsf{Merge}}

\algrenewcommand\algorithmicindent{1.35em}
\title{Tight Quantum Query Bounds for Minimum Cut and Multicut}
\author{Tianhang Lu$^{\ast}$\qquad Runtian Ren$^{\ast}$\qquad Shengcai Liu$^{\dagger}$\qquad Ke Tang$^{\dagger}$\\[0.65em]
{\small Guangdong Provincial Key Laboratory of Brain-Inspired Intelligent Computation}\\
{\small Department of Computer Science and Engineering}\\
{\small Southern University of Science and Technology, Shenzhen 518055, China}\\
{\small \texttt{liusc3@sustech.edu.cn}, \texttt{tangk3@sustech.edu.cn}}\\[0.3em]
{\footnotesize $^{\ast}$Equal contribution.\qquad $^{\dagger}$Corresponding authors.}}
\date{}
\makeatletter
\renewcommand{\@maketitle}{%
  \begin{center}
    \parbox{.64\linewidth}{\centering\LARGE\bfseries\@title\par}\par
    \vspace{.85em}
    {\large\begin{tabular}[t]{c}\@author\end{tabular}\par}
  \end{center}}
\makeatother
\hypersetup{pdftitle={Tight Quantum Query Bounds for Minimum Cut and Multicut},
 pdfauthor={Tianhang Lu, Runtian Ren, Shengcai Liu, Ke Tang},
 pdfsubject={Quantum query complexity of exact cuts in simple undirected unweighted graphs}}
\begin{document}
\maketitle

\begin{abstract}
We determine the bounded-error quantum query complexity of three exact cut problems
on simple unweighted undirected graphs in the adjacency-array model.
Both global minimum cut and minimum $s$--$t$ cut require $\Theta(n^{3/2})$ queries.
For every integer $k\ge1$, multicut with at most $k$ prescribed pairs
requires $\Theta(n^{3/2}\sqrt{\min\{k,n\}})$ queries.
The algorithm groups vertices by sampled neighbors and allows a group to meet several
parts of an optimum. Two rounds of random merging control the cost of learning the
edges between groups. A single quantum procedure lists these edges, which identify
the vertices we must separate before contraction.
For the lower bounds we switch edges while preserving all degrees. The switches
change which partitions are optimal, so the bounds hold even when only a partition
is requested.
\end{abstract}

\section{Introduction}\label{sec:intro}

How much more of a graph must a quantum algorithm inspect when we prescribe which
vertices a cut must separate? A global minimum cut separates the graph into two
nonempty sides with as few crossing edges as possible. An $s$--$t$ cut
must separate two specified vertices. In multicut we are given
a set of demand pairs and may use any number of parts, provided the endpoints
of each pair lie in different parts. Again we minimize the number of crossing edges.

In the adjacency-array model a query returns a degree or one neighbor of a vertex.
Prescribing one pair leaves the worst-case query complexity unchanged.
For multicut the cost grows with the square root of the demand budget
until it reaches quadratic order at a linear budget.

\begin{theorem}\label{thm:intro-main}
In the adjacency-array model, exact multicut on $n$-vertex simple
unweighted undirected graphs with at most $k$ explicit demand pairs
has bounded-error quantum query complexity
$$\Theta\!\left(n^{3/2}\sqrt{\min\{k,n\}}\right) \qquad\text{for } k\ge1.$$
\end{theorem}

Taking $k=1$ gives a tight bound of $\Theta(n^{3/2})$ queries for $s$--$t$
minimum cut. Global minimum cut has the same query complexity, as we prove
in Sections~\ref{sec:applications} and~\ref{sec:global-lower}.

For all three problems, our algorithms return an optimum value, a partition
and the crossing edges together with probability at least $2/3$ on every input.
Each lower bound
holds for any one of these outputs alone. The graph may be disconnected,
its neighbor arrays may have arbitrary fixed orders, and different demands
may share endpoints. The lower bounds already hold on connected graphs
with sorted arrays and, for multicut, disjoint demand pairs.

We take the worst case over all $n$-vertex graphs and, for multicut,
all sets of at most $k$ demands.

Write $\kappa=\min\{k,n\}$. For an input with $m$ edges our algorithms use
$$O(n+\sqrt{mn})\quad\text{for global minimum cut},\qquad
 O\!\left(n+\min\{m,n^{3/2}\sqrt{\kappa}\}\right)\quad\text{for multicut}.$$
The hard families have $\Theta(n^2)$ edges, which suffices for the
worst-case lower bounds. We leave open the optimal dependence on
$m$ at each prescribed edge count. We count queries to the graph.
Solving the explicit multicut instance produced by the algorithm may take
exponential time.

\subsection{Why a Single Optimum Suffices}

Suppose we can partition the vertices into groups, each contained in a part
of some fixed optimum. No edge within a group crosses this optimum.
If we know all edges between groups, we can therefore contract the groups and
optimize on the resulting graph. The challenge is to find groups that are
large enough to make the edges between them affordable to learn.

For a global minimum cut, one can use information about all nearly minimum cuts
to guide contraction~\cite{RSW18,AL21}. A prescribed demand can force a cut
through a highly connected region even if a single edge disconnects the graph
elsewhere. We use a local property that holds for all three problems.

\paragraph{A vertex in the wrong part.}
Fix an optimal multicut and a vertex $x$ that belongs to no demand pair.
For any other part $A$, moving $x$ into $A$ would preserve feasibility.
It follows that $x$ has at least as many neighbors in its own part as in $A$.
In particular, at most half its neighbors belong to $A$.
The distinction matters when there are many parts. If the three leaves of a
star must be pairwise separated, the center has only one neighbor in its
own part in every optimum. It still has at most half its neighbors in any
one other part.

We group vertices that choose the same sampled neighbor. Imagine assigning
each group to the part containing that neighbor. Some vertices may be assigned
incorrectly. A vertex assigned to a wrong part $A$ has at least half its
neighbors outside $A$. Each such neighbor in its group must itself be
incorrectly assigned. If the total number of errors is small relative to the
degree of the vertex, many of its neighbors must lie outside the group.
We can test this last condition without knowing the optimum. We read the
entire rows of the vertices passing the test and separate them from their
groups before contracting.

\paragraph{Paying for the test.}
Write $d_x$ for the degree of $x$. Listing all edges between groups gives
the outside degree of every vertex. To pay for this list, we orient each
edge from its endpoint of smaller degree. A weighted quantum query procedure
makes reporting $xy$ cheaper when one of its endpoints has low degree.
The relevant quantity is $\min\{d_x,d_y\}$.

Two rounds of merging make the list affordable. We sample uniform edges and
merge the groups at their endpoints. The first round reduces the number of
edges between groups. This lets us set aside vertices whose degrees are large
compared with the sizes of their groups. The sum of the maximum degrees of
the remaining groups is then at most $2n$. Merging two groups along $xy$
reduces this sum by at least $\min\{d_x,d_y\}$. This is exactly the quantity
that controls the cost of reporting the edge. We use the second round to
bound the total of these quantities, and learn the list in a single quantum
computation with constant error for the whole list.

\paragraph{Where the demand budget enters.}
Isolating one endpoint of each demand costs at most $k(n-1)$ edges.
The optimum is also at most $m$, so it is at most $n\kappa$ for every
budget. This bounds the expected total degree of misassigned vertices
by $2n\kappa$ and limits the risk of merging groups assigned to different
parts. A degree threshold of order $\sqrt{n\kappa}$ balances the costs
of reading short rows and listing the remaining edges between groups.
For global minimum cut we can use the average degree in place of
$n\kappa$, after saving the cheapest singleton cut as a separate candidate.

\subsection{Forcing the Optimum to Change}

A lower bound for computing the value need not apply to finding a partition.
If the same partition is optimal on every input in a hard family, an algorithm
can return that partition without learning its cost. Our constructions give
the algorithm two competing choices. One has fixed cost. The other costs twice
the Hamming weight of a hidden Boolean matrix. Crossing a threshold changes
which choice every optimum makes.

A matrix entry switches two edges without changing any degree. The matrix has
$\Theta(n^2)$ variable entries, and a single adjacency-array query can be
simulated with two bit queries. For global minimum cut the fixed cost is
the degree of one vertex. For multicut, each of $\Theta(\kappa)$ demand pairs
adds $\Theta(n)$ to the fixed cost. Distinguishing two Hamming weights
around the resulting threshold of order $n\kappa$ requires
$\Omega(n^{3/2}\sqrt{\kappa})$ bit queries. To exclude partitions that make
only some of the prescribed separations by splitting the core of the graph,
we give an improving move for every such partition.

\subsection{Related Work}

Apers and Lee~\cite{AL21} gave a quantum algorithm for global minimum cut
using $\OO(\sqrt{mn})$ adjacency-array queries on connected unweighted
graphs. Here $\OO$ suppresses polylogarithmic factors. Their algorithm uses
quantum sparsification~\cite{AdW23} and contraction. In the revised version
of their paper, Apers and Lee~\cite[Theorems~5 and~29]{AL26} give the same
bound on running time and prove an $\Omega(n^{3/2})$ query lower bound
on dense unweighted graphs, even with sorted arrays. They and the present
authors obtained the unweighted lower bound independently. In their
construction the fixed cut separates a clique attached by a matching.
In ours it isolates a single vertex. Appendix~\ref{sec:regular} shows how
to retain hardness when every vertex has the same degree.

For a prescribed pair, Apers, Auza, and Lee~\cite{AAL24} combine a
sparsifier with a flow computation and contraction to obtain
$\OO(\sqrt m\,n^{5/6})$ queries on simple unweighted graphs.
Senge~\cite[Section~10.33.11]{Senge} reports an $\OO(n^{7/4})$ query
bound and an independent $\Omega(n^{3/2})$ lower bound.
In minimum $k$-cut, $k$ specifies the number of components~\cite{Li19}.
In multicut it bounds the number of prescribed pairs.
Multicut-mimicking networks~\cite{Wahlstrom22} also preserve terminal
separation values. Our task includes acquiring the graph on which we
perform the final optimization.

The grouping step is related to random $2$-out contractions~\cite{GNT}
and star contractions~\cite{Star}. We keep sampled vertices as singletons,
so a vertex can name a group without belonging to it. Our quantum procedure
builds on the connection between decision trees and quantum queries
developed by Lin and Lin~\cite{LL} and Beigi and Taghavi~\cite{BT}.
We use the state-conversion theorem of Lee et al.~\cite{LMRSS} with
weights that vary from one adjacency row to another.

\paragraph{Organization.}
Section~\ref{sec:model} reduces the three upper bounds to learning one
quotient graph. Section~\ref{sec:upper} constructs the groups and proves
that the repair preserves an optimum. Section~\ref{sec:listing} bounds
the query cost. Section~\ref{sec:lower-tools} describes the switches.
Sections~\ref{sec:global-lower} and~\ref{sec:lower} prove the lower bounds.

\section{Reducing the Three Problems to Contraction}\label{sec:model}

We work with a simple unweighted undirected graph $G=(V,E)$ on $V=[n]$,
where $n\ge2$ and $m=|E|$. Write $N(x)$ for the neighbors of $x$ and
$d_x=|N(x)|$. For $U\subseteq V$, put
$$
 \delta_G(U)=\{xy\in E:x\in U,\ y\notin U\},\qquad
 \vol(U)=\sum_{x\in U}d_x.
$$
For a partition $\Pi$ of $V$, let $\Pi(x)$ be its part containing $x$.
Write $E_G(\Pi)$ for the edges whose endpoints belong to different parts
and $\operatorname{cost}_G(\Pi)=|E_G(\Pi)|$.

\paragraph{Queries.}
Each vertex has a fixed ordering of its neighbors. A query specifies
a vertex and either asks for its degree or supplies an array index $i$
and asks for the $i$th neighbor. Invalid indices return $\bot$. The oracle
adds the encoded answer to a register by bitwise exclusive or, allowing
superpositions of inputs. Both types of queries are charged. We need no
reverse indices. After $n$ degree queries we know $m$ and can use prefix
sums to index all $2m$ array positions. Full acquisition costs $n+2m$ queries.

We count the worst-case number of input queries, including on unsuccessful
executions. Computation on explicit data, including reversible table lookup
and exact optimization, is free in this model. The algorithm returns a
classical output and must succeed with probability at least $2/3$ on
each input.

\subsection{A Sufficient Condition for Contraction}

A partition $\calA$ \emph{refines} $\Pi$ if each part of $\calA$ is contained
in a part of $\Pi$. The quotient $G/\calA$ has one vertex per part of
$\calA$ and one edge for every edge in $E_G(\calA)$. We discard loops
and keep the original endpoints of each edge, even when several edges
become parallel. We say that we \emph{learn the quotient} when we return
$\calA$ and the exact list $E_G(\calA)$.

Every partition of the quotient lifts to a partition of $V$ of the same
cost. Indeed, the internal edges of the contracted parts never cross a lift,
and all other edges occur with their original multiplicities.
Conversely, if $\calA$ refines $\Pi$, then $\Pi$ is such a lift.
Figure~\ref{fig:quotient} illustrates the two directions.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,
 v/.style={circle,draw=cutblue,fill=white,minimum size=5.5mm,inner sep=0pt},
 e/.style={draw=black!64,line width=.8pt},
 cutmark/.style={draw=cutred,densely dashed,line width=1pt}]
\foreach \shift/\side in {0/0,5.45/1}{
 \begin{scope}[xshift=\shift cm]
 \ifnum\side=0
   \fill[cutblue!8,rounded corners=5pt] (.54,-1.04) rectangle (4.36,1.04);
   \draw[cutmark] (.48,-1.08)--(.48,1.08);
   \node at (2,1.47) {\textbf{(a)} Shore $\{s\}$};
 \else
   \fill[cutblue!8,rounded corners=5pt] (-.36,-1.04) rectangle (3.46,1.04);
   \draw[cutmark] (3.52,-1.08)--(3.52,1.08);
   \node at (2,1.47) {\textbf{(b)} Shore $V\setminus\{t\}$};
 \fi
 \coordinate (s) at (0,0); \coordinate (t) at (4,0);
 \coordinate (a) at (1.15,.62); \coordinate (b) at (2,-.62);
 \coordinate (c) at (2.85,.62);
 \draw[e] (s)--(a)--(c)--(t)--(b)--(s) (a)--(b)--(c);
 \foreach \id in {s,a,b,c,t} \node[v] at (\id) {$\id$};
 \end{scope}}
\begin{scope}[xshift=10.9cm]
 \node at (2,1.47) {\textbf{(c)} Exact quotient};
 \draw[e] (0,0)--node[above] {$2$} (2,0)--node[above] {$2$} (4,0);
 \node[v] at (0,0) {$s$}; \node[v] at (4,0) {$t$};
 \node[v,fill=cutgreen!10,draw=cutgreen,minimum size=8mm] at (2,0) {$Y$};
 \node at (2,-.79) {$Y=\{a,b,c\}$};
\end{scope}
\end{tikzpicture}
\caption{Recovering an exact cut for demand $\{s,t\}$. The dashed
lines show the two optimal cuts. The vertices $a,b,c$ change sides
together, so contracting $Y$ removes their three internal edges.
Each terminal has two edges to $Y$, giving the two weights in (c).
Either quotient cut lifts to an optimum of value two, as witnessed
by the edge-disjoint paths $s,b,t$ and $s,a,c,t$.}
\label{fig:quotient}
\end{figure}

Fix a set $X\subseteq V$ of vertices that must remain singletons.
For a part $A$ of $\Pi$ write $d_A(x)=|N(x)\cap A|$. The only local
condition we use is
$$
 d_A(x)\le d_x/2
 \qquad\text{for all }x\notin X\text{ and all }A\in\Pi
       \text{ with }A\ne\Pi(x).
 \eqtag{eq:local}
$$
It suffices that no single vertex outside $X$ can reduce the cost by
moving to another part. In fact, the cost change on moving $x$ to $A$ is
$d_{\Pi(x)}(x)-d_A(x)$. If it is nonnegative, then
$$
 2d_A(x)\le d_A(x)+d_{\Pi(x)}(x)\le d_x.
$$

\begin{theorem}[Learning a quotient]\label{up:main}
Let $X\subseteq V$ and $b\in[n]$ satisfy
$$
 \vol(X)\le2nb,\qquad 2m\le nb^2.
 \eqtag{eq:scale}
$$
There is a quantum algorithm using $O(n+\min\{m,nb\})$ adjacency-array
queries with the following guarantee. For any fixed partition $\Pi$
satisfying~\eqref{eq:local} and $\operatorname{cost}_G(\Pi)\le b^2$,
with probability at least $2/3$ the algorithm learns a quotient
$G/\calA$ such that $\calA$ refines $\Pi$ and every vertex of $X$
is a singleton of $\calA$.
\end{theorem}

The algorithm takes $X$ and $b$ as input. It never sees $\Pi$.
The probability statement applies to each fixed $\Pi$ separately.
In particular, the one-part partition satisfies the hypotheses, so the
algorithm always has probability at least $2/3$ of learning an exact
quotient even when no specific optimum is needed.

\subsection{Deriving the Upper Bounds}\label{sec:applications}

\begin{proof}[Proof of the three upper bounds]
We first give the reduction for prescribed pairs and then explain how to
choose a cut when no pair is prescribed.

\paragraph{Multicut.}
Let $\calR$ be a set of at most $k$ explicit demands, each an unordered pair
of distinct vertices, and let $X$ be the set of demand endpoints.
A partition is feasible if it separates the endpoints of every
pair in $\calR$. Its crossing edges form a feasible deletion set.
Conversely, the components left by any feasible edge deletion give a
feasible partition whose crossing edges are among the deleted edges.
Thus the two optima agree.

Fix an optimal feasible partition $\Pi$. Moving any vertex outside $X$ preserves
all demands, so~\eqref{eq:local} holds. Isolating one endpoint of each
demand, with each chosen vertex forming a singleton, gives
$$
 \operatorname{cost}_G(\Pi)\le\min\{m,k(n-1)\}.
$$
With $\kappa=\min\{k,n\}$, take $b=\lceil\sqrt{n\kappa}\rceil$.
The cost is at most $n\kappa\le b^2$ since $m\le n(n-1)/2$.
We have $|X|\le\min\{2k,n\}\le2\kappa\le2b$ and $2m\le n(n-1)\le nb^2$,
so~\eqref{eq:scale} holds. Use Theorem~\ref{up:main} and solve multicut
on the explicit quotient, keeping every demand between its two singleton
vertices. Every feasible solution lifts at the same cost. On the success
event $\Pi$ projects to the quotient, so lifting a quotient optimum gives
an original optimum, including the complete list of its crossing edges.
The number of queries is
$$
 O\!\left(n+\min\{m,n^{3/2}\sqrt{\kappa}\}\right).
 \eqtag{eq:multi-upper}
$$

\paragraph{Prescribed $s$--$t$ minimum cut.}
Use the single demand $\{s,t\}$. Every $s$--$t$ cut is a feasible
multicut. Conversely, the part containing $s$ in a feasible partition
excludes $t$ and its boundary is a subset of the partition's crossing
edges. Thus an optimal partition gives a minimum source side and its value.
Equivalently we may solve the ordinary $s$--$t$ minimum-cut problem
on the quotient. Equation~\eqref{eq:multi-upper} gives $O(n^{3/2})$ queries.

\paragraph{Global minimum cut.}
Write $\lambda(G)$ for the minimum of $|\delta_G(S)|$ over nonempty proper subsets $S$.
Read the degrees once and keep a singleton of minimum degree as a
candidate. Its row gives all its crossing edges in at most $n-1$ queries.
Set
$$
 X=\varnothing,\qquad b=\left\lceil\sqrt{\max\{1,2m/n\}}\right\rceil.
$$
Learn the quotient of Theorem~\ref{up:main}. If it has at least two
vertices, find a global minimum cut in it and compare its lift with the
singleton candidate. If it has one vertex, return the singleton.

If a singleton is optimal, no cut of a correctly learned quotient can
beat it. Otherwise fix a minimum cut $\Pi$ with at least two vertices
on each side. Every single-vertex move preserves two nonempty sides,
so~\eqref{eq:local} holds. Moreover,
$$
 \operatorname{cost}_G(\Pi)\le\min_x d_x\le2m/n\le b^2 .
$$
The successful quotient then has at least two vertices and preserves
$\Pi$. In either case the answer is correct with probability at least
$2/3$. The cost is $O(n+\sqrt{mn})=O(n^{3/2})$ queries.
\end{proof}

\section{Grouping Vertices and Repairing the Partition}\label{sec:upper}

We now prove Theorem~\ref{up:main}. Fix $X$ and $b$ satisfying~\eqref{eq:scale}.
The algorithm first groups vertices using a small sample, then merges some
groups, and finally separates individual vertices whose rows have many
neighbors outside their group. We call the groups maintained by the
algorithm \emph{classes} and reserve \emph{parts} for the fixed partition
$\Pi$ used in the analysis.

\subsection{The Algorithm}

To \emph{expose} a vertex is to read its entire row and keep it as a
singleton in the quotient. We cache all exposed rows. The remaining
vertices are \emph{active}. At any given time, $\calC$ denotes the family
of nonempty active classes, and $C(x)$ is the class of an active vertex $x$.
Whenever we expose a set of vertices, we first decide which vertices to
expose using the current classes. We then remove them simultaneously,
keeping the remaining members of each class together.

The initial classes should be few enough that merging them is inexpensive.
We draw a sample $P$ by including each vertex independently with probability
$1/b$. Exposing the sampled vertices tells us $N(x)\cap P$ for every $x$,
since the graph is undirected. Each active vertex chooses a uniform
neighbor in this intersection. The chosen neighbor names the class
and remains a singleton, as in Figure~\ref{fig:labels}. If the intersection
is empty, we pay for the whole row. This choice avoids having to make
the sample large enough to hit every neighborhood.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=.95cm,y=1cm,font=\small,text=black,
  sample/.style={circle,draw=black,fill=white,thick,minimum size=6.3mm,inner sep=1pt}]
\node[anchor=east] at (1.76,1.85) {Sample $P$};
\node[anchor=east] at (1.76,.35) {Vertices};
\draw[rounded corners=4pt,fill=cutblue!9,draw=cutblue,thick] (2.06,-.02) rectangle (4.23,.72);
\draw[rounded corners=4pt,fill=cutgreen!9,draw=cutgreen,thick] (5.0,-.02) rectangle (7.17,.72);
\draw[rounded corners=3pt,draw=cutred,thick,densely dashed] (7.93,-.02) rectangle (8.89,.72);
\draw[cutblue,very thick] (2.53,.72)--(3.145,1.85)--(3.76,.72);
\draw[cutgreen,very thick] (5.47,.72)--(6.085,1.85)--(6.70,.72);
\draw[black!65,densely dotted,thick] (3.76,.72)--(4.615,1.85)--(5.47,.72);
\foreach \name/\x in {p/3.145,q/4.615,r/6.085}{\node[sample] at (\x,1.85) {$\name$};}
\foreach \i/\x in {1/2.53,2/3.76,3/5.47,4/6.70,5/8.41}{\node at (\x,.35) {$x_{\i}$};}
\draw[cutblue,very thick] (9.68,1.85)--(10.04,1.85);
\draw[cutgreen,very thick] (10.04,1.85)--(10.40,1.85);
\draw[black!65,densely dotted,thick] (9.68,1.16)--(10.40,1.16);
\draw[cutred,densely dashed,thick,rounded corners=1pt] (9.76,.29) rectangle (10.32,.63);
\node[anchor=west] at (10.53,1.85) {Chosen neighbor};
\node[anchor=west] at (10.53,1.16) {Other choice};
\node[anchor=west] at (10.53,.46) {Expose the row};
\end{tikzpicture}
\caption{Grouping by sampled neighbors. Only edges to the sample are shown. The vertices $x_2$ and $x_3$ could both have chosen $q$. They chose $p$ and $r$, respectively. The row of $x_5$ is read in full because it has no sampled neighbor.}\label{fig:labels}
\end{figure}

A call to $\merge(T)$ draws $T$ independent uniform edges with replacement.
To draw an edge we choose a uniform position among the $2m$ adjacency
entries and query it. Each edge has exactly two positions. If the sampled
edge joins different active classes, we merge those two classes. All
other draws leave the classes unchanged. The active set is fixed during
a call.

Algorithm~\ref{alg:quotient} uses two calls with fresh randomness.
For now suppose the quantum listing step returns the true set $J$.
Section~\ref{sec:listing} gives the procedure and fixes the query
budgets, including on branches where a step fails.

\begin{algorithm}[htb]
\caption{Learning a quotient of $G$}\label{alg:quotient}
\begin{algorithmic}[1]
\Require Degree and neighbor access to $G$, a set $X$ and a scale $b$ as in~\eqref{eq:scale}.
\Ensure A partition $\calA$ and the original edges joining distinct parts of $\calA$.
\State Read the degrees and compute $m$. If $m\le nb$, read all rows and return the singleton partition and $E$.\label{line:full}
\State Set $D=16b$ and $T=\lfloor m/(64b^2)\rfloor$.
\State Include each vertex independently in $P$ with probability $1/b$.
\State Expose $P\cup X$, all vertices of degree below $D$, and all vertices with no neighbor in $P$.\label{line:base}
\State Each active $x$ chooses a uniform $p(x)\in N(x)\cap P$. Group active vertices by $p(x)$.\label{line:group}
\State Run $\merge(T)$. Expose all active $x$ with $d_x>2|C(x)|$.\label{line:first}
\State Run $\merge(T)$ again. Learn the set $J$ of edges joining distinct active classes.\label{line:second}
\State For each active $x$, compute $a_x=|N(x)\setminus C(x)|$ from $J$ and the exposed rows.\label{line:outside}
\State Expose all active $x$ with $a_x\ge d_x/4$.\label{line:repair}
\State Form $\calA$ from the remaining classes and the exposed singletons.
\State \Return $\calA$ and the edges crossing it, using the exposed rows and $J$.\label{line:return}
\end{algorithmic}
\end{algorithm}

The two exposure tests use different information. At line~\ref{line:first}
we know the size of each class, which bounds how many neighbors a vertex
can have in it. At line~\ref{line:outside} we know the outside degree
exactly. The list $J$ gives the neighbors in all other active classes,
and previously exposed rows give all exposed neighbors.

To construct the final list, take each edge incident to an exposed vertex
from its row, counting it once if both endpoints were exposed. Add the
edges of $J$ whose endpoints both remain active. An edge internal to a
class when $J$ was learned can cross $\calA$ only if an endpoint was
exposed at line~\ref{line:repair}. Thus the output includes every
quotient edge exactly once.

\subsection{Preserving a Fixed Partition}\label{sec:repair}

Fix a partition $\Pi$ as in Theorem~\ref{up:main} before the sample is
drawn. Write $\lambda=\operatorname{cost}_G(\Pi)\le b^2$. For the
analysis, assign every vertex active at line~\ref{line:group} the
provisional part $\widehat c(x)=\Pi(p(x))$. For each vertex already
exposed put $\widehat c(x)=\Pi(x)$. Keep these assignments fixed, even
if more vertices are exposed. Let
$$
 W=\{x:\widehat c(x)\ne\Pi(x)\},\qquad
 F=\{xy\in E:\widehat c(x)\ne\widehat c(y)\}.
$$
Neither the algorithm nor the quantum listing step uses these sets.

\begin{lemma}\label{up:repair}
If the list $J$ is supplied exactly and the row budget is unrestricted,
the output of Algorithm~\ref{alg:quotient} refines $\Pi$ with probability
at least $7/8$.
\end{lemma}

\begin{proof}
The full-reading branch is immediate. For the other branch, let $r_x$
be the number of neighbors of $x$ outside $\Pi(x)$. Consider a vertex
$x\notin X$ of degree at least $D$. Conditional on $x\notin P$ and
$N(x)\cap P\ne\varnothing$, the sampling and the choice of $p(x)$ treat
all neighbors of $x$ symmetrically. Hence $p(x)$ is uniform on $N(x)$
under this conditioning. In all other cases $x$ is exposed. Thus
$\Pr(x\in W)\le r_x/d_x$ for $d_x>0$. Each edge of $F$ crosses $\Pi$
or has an endpoint in $W$. Consequently
$$
 \E\vol(W)\le\sum_x r_x=2\lambda,\qquad
 \E|F|\le\lambda+\E\vol(W)\le3b^2.
 \eqtag{eq:error}
$$
Every vertex in $W$ has degree at least $16b$. Markov's inequality gives
$$
 \Pr(|W|>4b)\le\frac{2b^2}{16b\cdot4b}=\frac1{32}.
$$
Condition on the sample and all the choices of $p(x)$, which fixes $F$.
The two calls draw $2T$ uniform edges of the original graph, regardless
of the removals between calls. By a union bound and~\eqref{eq:error},
the probability that either call draws an edge of $F$, averaged over
the conditioning, is at most
$$
 \frac{2T}{m}\E|F|\le\frac{3}{32}.
$$
Outside these two events, $|W|\le4b$ and every class has a common
provisional part. Indeed, this holds initially, and any merge along an
edge outside $F$ preserves it.

Now consider an active $x\in W$ just before line~\ref{line:repair}.
Its provisional part $A=\widehat c(x)$ differs from $\Pi(x)$, and
$x\notin X$. By~\eqref{eq:local}, at most $d_x/2$ neighbors lie in $A$.
As Figure~\ref{fig:repair} shows, each neighbor in $C(x)$ outside $A$
has provisional part $A$ and hence belongs to $W$. Since the graph is
simple, these vertices account for at most $|W|$ neighbors of $x$.
All remaining neighbors outside $A$ contribute to $a_x$. Hence
$$
 a_x\ge d_x-d_A(x)-|W|
     \ge d_x/2-4b\ge d_x/4.
 \eqtag{eq:repair}
$$
\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,
  group/.style={minimum height=1.10cm,minimum width=4.35cm,
    rounded corners=3pt,draw=#1,fill=#1!6,align=center},
  arc/.style={draw=black!60,line width=.65pt}]
  \node[circle,draw=cutred,fill=cutred!6,line width=.8pt,minimum size=7.5mm] (x) at (0,1.74) {$x$};
  \node[anchor=east] at (-.48,1.74) {Provisional part $A$};
  \node[anchor=west] at (.48,1.74) {True part $\Pi(x)\ne A$};
  \node[group=cutblue] (a) at (-4.94,0) {In $A$\\[2pt]$d_A(x)\le d_x/2$};
  \node[group=cutred] (w) at (0,0) {Outside $A$, in $C(x)$\\[2pt]At most $|W|\le4b$};
  \node[group=cutgreen] (b) at (4.94,0) {Outside both $A$ and $C(x)$\\[2pt]At least $d_x/2-4b$};
  \draw[arc] (x.south west) -- (a.north);
  \draw[arc] (x.south) -- (w.north);
  \draw[arc] (x.south east) -- (b.north);
\end{tikzpicture}
\caption{The neighbors of a wrongly assigned vertex $x$, divided into three
disjoint sets. Every neighbor in the middle set is also wrongly assigned.
The last set alone forces $x$ to pass the outside-degree test.}
\label{fig:repair}
\end{figure}

The last test exposes all remaining errors. Each surviving class
therefore lies in one part of $\Pi$, and all other vertices are
singletons. The probability of the two excluded events is at most
$1/32+3/32=1/8$.
\end{proof}

\section{Learning the Edges Between Classes}\label{sec:listing}

The algorithm uses quantum queries in superposition only at
line~\ref{line:second}. We first determine which quantity controls the
cost of this step. We then show why the two calls to $\merge$ control
that quantity while keeping the cost of the exposed rows small.

\subsection{Weighted Queries to an Array}

Consider a string with a distinguished symbol zero. A nonzero answer
will give the name of a neighbor. Each position has its own weight,
which lets us charge different amounts for reporting neighbors in rows
of different lengths. The following form of the decision-tree bound
uses one error budget for the entire string.

\begin{lemma}\label{lem:learn}
Let $z\in\{0,\ldots,n\}^M$ and let $w_i>0$ be known weights. Define
$$
 \calL(z)=\sum_{i:z_i=0} w_i+\sum_{i:z_i\ne0}(1+1/w_i).
 \eqtag{eq:charge}
$$
Given $L\ge1$, a quantum algorithm uses $O(L)$ queries on every input
and returns the entire string $z$ with probability at least $31/32$
whenever $\calL(z)\le L$.
\end{lemma}

\begin{proof}
Restrict attention to the set of strings of charge at most $L$.
The task is to convert a common starting state to the orthogonal
output states $|z\rangle$. The difference between the initial and
target Gram matrices has entry $\one_{z\ne z'}$ at $(z,z')$.
By the filtered $\gamma_2$ upper bound for state conversion
of Lee et al.~\cite[Theorem~4.1]{LMRSS}, it suffices to exhibit vectors
$u_{z,i},v_{z,i}$ with
$$
 \sum_{i:z_i\ne z'_i}\langle u_{z,i},v_{z',i}\rangle=\one_{z\ne z'},
 \qquad
 \max\left\{\sum_i\|u_{z,i}\|^2,\sum_i\|v_{z,i}\|^2\right\}\le L.
$$
The first identity is required for every pair in the restricted set
and the norm bound for each string in it.

Use the decision tree that reads the string in order and predicts zero.
Label the node at position $i$ by the prefix $z_{<i}$, with distinct
prefixes represented by orthogonal unit vectors. Take
$$
 u_{z,i}=|z_{<i}\rangle\otimes u,\qquad
 v_{z,i}=|z_{<i}\rangle\otimes v .
$$
For orthonormal vectors $e_0,e_1,e_2$, choose the factors as follows.
$$
\begin{array}{c|cc}
 &u&v\\ \hline
\rule{0pt}{2.8ex} z_i=0 &\sqrt{w_i}\,e_0&\sqrt{w_i}\,e_1\\[3pt]
 z_i\ne0&w_i^{-1/2}e_1+e_2&w_i^{-1/2}e_0+e_2
\end{array}
$$
For different strings, only their first disagreement has equal prefixes
and unequal answers. At that position the inner product is one, from
the $e_0$ or $e_1$ coordinate if one symbol is zero, and from $e_2$ if
both are nonzero. Equal strings give an empty sum. Both squared norm
sums are exactly $\calL(z)$. Choosing a sufficiently small constant
error in state conversion gives the claimed success probability upon
measurement. If the restricted set has at most one member, no queries
are needed. The circuit has the same query limit on strings outside
the restricted set, where its output is unrestricted.
\end{proof}

For each active edge $xy$ orient it from the endpoint with the
smaller pair $(d_x,x)$ in lexicographic order, using degrees in $G$.
At line~\ref{line:second} freeze the classes after the second round.
Concatenate the active rows, assigning weight $w_{x,i}=b/d_x$
to every position in row $x$. If $y$ is the $i$th neighbor of $x$, put
$$
 z_{x,i}=
 \begin{cases}
 y & \text{if } y \text{ is active},\ C(y)\ne C(x)
                    \text{ and } (d_x,x)<(d_y,y),\\
 0 & \text{otherwise}.
 \end{cases}
 \eqtag{eq:string}
$$
Given $y$, all tests in~\eqref{eq:string} use known tables. One query
to the string therefore uses at most two graph queries, including
uncomputation. The nonzero answers identify both endpoints of every
edge of $J$, exactly once. An empty list of active rows needs no queries.

The zero answers in row $x$ cost at most $d_x(b/d_x)=b$. A nonzero
answer for $xy$ costs $1+\min\{d_x,d_y\}/b$. Consequently
$$
 \calL(z)\le nb+|J|+\frac{M_J}{b},
 \qquad M_J=\sum_{xy\in J}\min\{d_x,d_y\}.
 \eqtag{eq:list-cost}
$$
Since both endpoints of every edge of $J$ have degree at least $16b$,
we have $|J|\le M_J/(16b)$. It remains to bound $\E M_J$ by $O(nb^2)$.

\subsection{Two Bounds from the Same Sampling Process}

During a call to $\merge$ the active set stays fixed and classes only
coalesce. This monotonicity lets us use all the draws to bound the
edges that remain after the last draw.

\begin{lemma}\label{lem:draws}
Fix the history at the start of a call to $\merge(T)$, where $m>0$.
Assign a fixed nonnegative charge $g_e$ to each active edge. Suppose
a nonnegative potential starts at $\Phi_0$, stays unchanged on a draw
that makes no merge, and drops by at least $g_e$ on a merge along $e$.
If $J_T$ consists of the active edges between classes at the end, then
$$
 \E\sum_{e\in J_T}g_e\le\frac{m}{T+1}\Phi_0.
$$
\end{lemma}

\begin{proof}
Let $Z_j$ be the remaining charge after $j$ draws. Consider one extra
draw under the same rule. Conditional on the history up through draw
$j$, the expected charge paid by draw $j+1$ is $Z_j/m$. Indeed, each
eligible edge is sampled with probability $1/m$, and every other draw
pays zero. Since $Z_j$ never increases and the potential pays for all
$T+1$ draws,
$$
 \frac{T+1}{m}\E Z_T
 \le \sum_{j=0}^T\frac{\E Z_j}{m}\le\Phi_0 .
$$
This includes $T=0$.
\end{proof}

We analyze the execution with an exact list $J$ and no budget limits.
All expectations below include runs in which the fixed partition fails
to survive. Write $U_0,U_1,U_2$ for the cumulative sets of exposed
vertices after lines~\ref{line:base}, \ref{line:first}
and~\ref{line:repair}, respectively. We may assume $m>nb$, since
otherwise line~\ref{line:full} is sufficient.

\paragraph{Initial rows.}
The expected volume of $P$ is $2m/b$. The probability that $x$ has
no sampled neighbor is $(1-1/b)^{d_x}$. By~\eqref{eq:scale} and
$u e^{-u}\le1$ for $u\ge0$,
$$
 \E\vol(U_0)\le\vol(X)+16nb+\frac{2m}{b}
      +\sum_x d_x e^{-d_x/b}\le20nb .
 \eqtag{eq:initial}
$$

For both subsequent tests, let $U$ be the exposed set just before the
test and $R$ the current number of active edges between classes.
The outside degrees at this time satisfy
$$
 \sum_{x\notin U}|N(x)\setminus C(x)|\le 2R+\vol(U).
 \eqtag{eq:outside}
$$
Each active edge between classes is counted twice. Edges to exposed
vertices are counted once and contribute at most $\vol(U)$.

\paragraph{First round.}
Use unit charges and the number of classes as potential.
Initially this number is at most $|P|$ and $\E|P|=n/b$.
Since $m/(T+1)\le64b^2$, Lemma~\ref{lem:draws} bounds the number
$R_1$ of active edges between classes just after the first call by
$$
 \E R_1\le64b^2\,\E|P|=64nb.
$$
We do not have to learn these edges. If $d_x>2|C(x)|$, then
simplicity implies that more than half the neighbors of $x$ lie
outside $C(x)$. By~\eqref{eq:outside}, exposing these vertices gives
$$
 \vol(U_1)\le\vol(U_0)+2\bigl(2R_1+\vol(U_0)\bigr),\qquad
 \E\vol(U_1)\le316nb .
 \eqtag{eq:round-one}
$$
For each remaining class $C$, let $s_C$ be its size just before the
test. Every surviving member has degree at most $2s_C$. The classes
before the test were disjoint. Thus the potential for the next call
satisfies the deterministic bound
$$
 \Phi(\calC)=\sum_{C\in\calC}\max_{x\in C}d_x
       \le2\sum_{C\in\calC}s_C\le2n .
 \eqtag{eq:potential}
$$
The sizes before exposure are essential here. A class may lose many
vertices in the test without a comparable drop in its maximum degree.

\paragraph{Second round.}
Merging classes of maximum degrees $u$ and $v$ along $xy$ decreases
$\Phi$ by
$$
 u+v-\max\{u,v\}=\min\{u,v\}\ge\min\{d_x,d_y\}.
$$
We can therefore take $g_{xy}=\min\{d_x,d_y\}$ in
Lemma~\ref{lem:draws}. The bound~\eqref{eq:potential} holds for every
history at the start of this call. Averaging over those histories gives
$$
 \E M_J\le64b^2\cdot2n=128nb^2,\qquad
 \E |J|\le\frac{\E M_J}{16b}\le8nb.
 \eqtag{eq:round-two}
$$
The minimum of the endpoint degrees in this estimate is precisely
the term paid for reporting the edge in~\eqref{eq:list-cost}.

\subsection{Worst-Case Budgets and Success Probability}

\begin{proof}[Proof of Theorem~\ref{up:main}]
At the final test, each vertex we expose satisfies $d_x\le4a_x$.
Applying~\eqref{eq:outside} again and using
\eqref{eq:round-one}--\eqref{eq:round-two} yields
$$
 \E\vol(U_2)\le5\E\vol(U_1)+8\E|J|\le1644nb.
$$
We pay only for this cumulative volume since rows are cached.
By~\eqref{eq:list-cost} and~\eqref{eq:round-two},
$$
 \E\calL(z)\le nb+8nb+128nb=137nb .
$$

Set $L=2^{14}nb$. Stop if reading more rows would exceed $L$ queries,
and give Lemma~\ref{lem:learn} the same limit $L$ on the charge.
The actual charge need not be known. By Markov's inequality the
probability in the ideal execution that
$\vol(U_2)+\calL(z)>L$ is at most $1781/2^{14}<1/8$.
For any fixed classical choices outside this event the string is
within the charge limit. With probability at least $31/32$ the
quantum procedure returns it correctly, in which case all row reads
fit the budget. We abort on a malformed answer and enforce the row
limit even after an undetected error. An abort counts as a failure.

Lemma~\ref{up:repair} accounts for at most $1/8$ additional failure
probability. The total is at most $1/8+1/8+1/32=9/32<1/3$.
The number of queries is at most $n$ for degrees, $2T\le n/64$ for
the draws by~\eqref{eq:scale}, $L$ for complete rows and $O(L)$ for
listing. Including the full-reading branch gives $O(n+\min\{m,nb\})$
queries on every execution.
\end{proof}

\section{A Common Construction for the Lower Bounds}\label{sec:lower-tools}

A graph that encodes a hard counting problem in its cut value may
still have a minimum-cut shore that is easy to find. For example,
if the same cut wins on every input, one can return that cut without
learning its value. Our reductions make the optimum itself change
when the hidden weight crosses a threshold. We first show how many
queries are needed to detect the change, then how to hide the bits
in a graph while keeping its labeled degrees fixed.

\subsection{A Hamming Weight Threshold}

We use the positive-weight adversary theorem~\cite{Ambainis02}. Related
counting bounds also follow from~\cite{NayakWu99}.

\begin{lemma}\label{lo:counting}
Let $N\ge2$ and $1\le p\le N-1$ be integers. Distinguishing Boolean
strings of Hamming weight $p-1$ from strings of Hamming weight $p+1$,
with success probability at least $2/3$ on every promised input, requires
$$
 \Omega\!\left(\sqrt{(N-p+1)(p+1)}\right)
$$
quantum bit queries.
\end{lemma}

\begin{proof}
Let $X,Y$ be the two Hamming layers. Relate $x\in X$ to $y\in Y$ when
two zero bits of $x$ are changed to one. Every $x$ has
$a=\binom{N-p+1}{2}$ related inputs, and every $y$ has
$b=\binom{p+1}{2}$. For a specified input and coordinate, the number of
related inputs differing there is at most $N-p$ on the $X$ side and
at most $p$ on the $Y$ side. The adversary bound is therefore
$$
 \Omega\!\left(\sqrt{\frac{ab}{(N-p)p}}\right)
 =\Omega\!\left(\frac12\sqrt{(N-p+1)(p+1)}\right).
$$
All factors are positive in the stated range, including $p=1$ and $p=N-1$.
\end{proof}

\subsection{Encoding the Matrix in Four Cliques}

For an integer $q\ge2$ and $x\in\{0,1\}^{q\times q}$, let $H_q(x)$
have four disjoint cliques
$$
 A=\{a_1,\ldots,a_q\},\quad B=\{b_1,\ldots,b_q\},\quad
 C=\{c_1,\ldots,c_q\},\quad D=\{d_1,\ldots,d_q\}.
$$
All edges have weight one. For each $(i,j)\in[q]^2$, add the two edges in the corresponding row of the table.
$$
\begin{array}{c|cc}
 x_{i,j}&\text{first edge}&\text{second edge}\\\hline
 0&a_i d_j&c_i b_j\\
 1&a_i b_j&c_i d_j
\end{array}
$$
Switches of this form occur in earlier graph-query
constructions~\cite{AL21,BGMP21}. Figure~\ref{fig:switch} shows
why we group $A$ with $D$ and $B$ with $C$. For this choice of
sides, summing the contributions of the $q^2$ switches gives
exactly $2|x|$ crossing edges.

For the query reduction we also need to control the ordering of
neighbors. Since every switch supplies one neighbor to each of its
four endpoints, we can reserve a slot for it before choosing $x$.
Lemma~\ref{sw:oracle} uses these slots to simulate a graph query
on a superposition of vertices and array indices.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,
 v/.style={circle,draw=cutblue,fill=white,minimum size=7mm,inner sep=1pt},
 edge/.style={line width=1.25pt,draw=cutblue}]
\foreach \shift/\bit/\num in {0/0/0,7.55/1/2}{
 \begin{scope}[xshift=\shift cm]
 \fill[cutblue!8,rounded corners=5pt] (-1.35,-.5) rectangle (1.35,2.05);
 \fill[cutgreen!9,rounded corners=5pt] (1.75,-.5) rectangle (4.45,2.05);
 \node at (0,2.4) {$A\cup D$}; \node at (3.1,2.4) {$B\cup C$};
 \draw[densely dashed,cutred,thick] (1.55,-.6)--(1.55,2.1);
 \coordinate (a) at (0,1.55); \coordinate (d) at (0,0);
 \coordinate (b) at (3.1,1.55); \coordinate (c) at (3.1,0);
 \ifnum\bit=0
  \draw[edge] (a)--(d) (b)--(c);
 \else
  \draw[edge] (a)--(b) (d)--(c);
 \fi
 \node[v] at (a) {$a_i$}; \node[v] at (d) {$d_j$};
 \node[v,draw=cutgreen] at (b) {$b_j$}; \node[v,draw=cutgreen] at (c) {$c_i$};
 \node at (1.55,-1.03) {$x_{i,j}=\bit$\qquad $\num$ crossing edges};
 \end{scope}}
\end{tikzpicture}
\caption{One bit, two edges, four unchanged degrees. The dashed
line fixes the same cut in both panels. Switching from zero to one
adds two crossing edges. At $a_i$ the $j$th switch slot changes
from $d_j$ to $b_j$, independently of every other bit.}
\label{fig:switch}
\end{figure}

\begin{lemma}\label{sw:core}
The graph $H_q(x)$ is simple, has $4q$ vertices and $4q^2-2q$ edges,
and every vertex has degree $2q-1$, independently of $x$.
Writing $t=|x|$, the nontrivial cuts that do not split a clique have the
following costs, with complementary shores identified.
$$
\begin{array}{c|c}
 \text{shore}&\text{cost}\\\hline
 A,B,C,D&q^2\\
 A\cup C&2q^2\\
 A\cup B&2(q^2-t)\\
 A\cup D&2t
\end{array}
$$
A cut splitting a clique has cost at least $q-1$.
If $0<t<q^2$, the graph is connected.
\end{lemma}

\begin{proof}
Each switch uses a different pair of indices, and its edges join different
cliques. Hence there are no repeated edges or overlaps with clique edges.
Every vertex has $q-1$ clique neighbors and $q$ switch neighbors. The edge
count is $4\binom q2+2q^2$. Each switch contributes one edge incident to
each clique, two across $(A\cup C,B\cup D)$, and either two or zero across
each of the other two bipartitions, as recorded in the table. These are all
seven unordered nontrivial cuts of four groups. Splitting a clique into
parts of sizes $s,q-s$ contributes $s(q-s)\ge q-1$ edges. Finally, a zero
switch joins $A$ to $D$ and $B$ to $C$, and a one switch joins those two
connected pairs. The cliques themselves are connected.
\end{proof}

\begin{lemma}\label{sw:oracle}
In a fixed labeling of $H_q(x)$, each query to a degree or a sorted
neighbor array can be simulated coherently with at most two bit
queries to $x$. The simulation also applies after adding or deleting
fixed edges whose positions relative to the switch entries are
independent of $x$.
\end{lemma}

\begin{proof}
Give the vertices consecutive identifiers in the order
$$
 a_1,c_1,a_2,c_2,\ldots,a_q,c_q,\ b_1,d_1,b_2,d_2,\ldots,b_q,d_q.
$$
In each row of $a_i$ or $c_i$ there is exactly one neighbor from
each consecutive pair $\{b_j,d_j\}$. In each row of $b_j$ or $d_j$
there is exactly one neighbor from each pair $\{a_i,c_i\}$. The
clique neighbors have fixed positions. The variable entries are
therefore at fixed ranks in sorted order, with the following answers.
$$
\begin{array}{c|cc}
 \text{row}&x_{i,j}=0&x_{i,j}=1\\\hline
 a_i&d_j&b_j\\
 c_i&b_j&d_j\\
 b_j&c_i&a_i\\
 d_j&a_i&c_i
\end{array}
$$
From the row and the requested index, compute the corresponding bit
position, query the bit into an ancilla, form the neighbor label
reversibly, and query the bit again to erase the ancilla. Uncompute
the temporary indices. On fixed-answer branches, including degree
queries and invalid slots, use any valid bit position and ignore
the bit in forming the answer. This works in superposition over
vertices, positions and query types. Known changes of fixed slots
only change the offsets. If some matrix entries are fixed in advance,
we use the same procedure on the remaining variable entries.
\end{proof}

We use the same core twice. A single new vertex sets the cost of
a competing global cut. For multicut we restrict the variable entries
to a square submatrix and attach several vertices, each incident to
one demand. Figure~\ref{fig:selector} compares the two choices.

\section{Lower Bounds for Global and Prescribed Minimum Cut}\label{sec:global-lower}

We construct a graph with two competing cuts. Both separate a fixed
pair of vertices. As a result, one classification of the optimal
shores proves both lower bounds.

\begin{theorem}\label{glob:main}
For every $n\ge33$ there is a family of connected $n$-vertex simple
unweighted undirected graphs with $\Theta(n^2)$ edges and a fixed
pair $s,t$ on which global minimum cut and $s$--$t$ minimum cut each
require $\Omega(n^{3/2})$ bounded-error quantum queries. This holds
for the value, a shore or the cut edges separately, even with sorted
neighbor arrays and the degree sequence and edge count given for free.
\end{theorem}

\subsection{A Cut of Fixed Cost}

Fix $q\ge8$ and set
$$
 N=q^2,\qquad r=\lfloor q/2\rfloor,\qquad
 p=\lfloor r/2\rfloor=\lfloor q/4\rfloor.
$$
Promise that $x\in\{0,1\}^{q\times q}$ has weight $p-1$ or $p+1$.
Start with $H_q(x)$ from Section~\ref{sec:lower-tools}, add a vertex $z$,
and join $z$ to $a_1,\ldots,a_r$. Call the resulting graph $G_x$.
It has
$$
 n_0=4q+1,\qquad m_0=4q^2-2q+r.
$$
The selected $A$-vertices have degree $2q$, all other core vertices have
degree $2q-1$, and $z$ has degree $r$. These quantities do not depend on
the input. Both promised layers satisfy $0<|x|<q^2$, so the graph is
connected by Lemma~\ref{sw:core}.

\begin{lemma}\label{glob:classification}
The minimum cut of $G_x$ is unique up to complement. Its value and a shore
are given by
$$
\begin{array}{c|c|c}
 |x|&\lambda(G_x)&\text{minimum-cut shore}\\\hline
 p-1&2(p-1)&A\cup D\cup\{z\}\\
 p+1&r&\{z\}.
\end{array}
$$
\end{lemma}

\begin{proof}
The cut isolating $z$ has size $r$. Any cut splitting one of the four
cliques has size at least $q-1>r$. Thus an optimum puts each clique on
one side in its entirety. If both sides contain core cliques, placing
$z$ with $A$ leaves the core cut cost unchanged, whereas placing it
opposite $A$ adds $r>0$. If all four cliques are on the same side, the
only nontrivial cut isolates $z$.

For $t=|x|$, the remaining core cut costs are listed in
Lemma~\ref{sw:core}. The entries $N$ and $2N$ exceed $r$, as does
$$
 2(N-t)\ge 2N-2(p+1)\ge 2N-r-2>r.
$$
The last inequality holds since $N=q^2$ and $r\le q/2$. Only the cut
with shore $A\cup D\cup\{z\}$, of size $2t$, and the cut isolating
$z$, of size $r$, can therefore minimize. Finally,
$$
 2(p-1)<r<2(p+1).
$$
These inequalities are strict whether $r$ is odd or even, and establish
both the values and uniqueness.
\end{proof}

For example, take $q=8$. The core contains $64$ switch positions and
the degree of $z$ is four. At weight one the cut separating $A\cup D$
from $B\cup C$ costs two when $z$ stays with $A$. At weight three
the same cut costs six, so isolating $z$ is cheaper. A single bit
of information about the output, whether $z$ is alone on its side,
therefore identifies the input layer.

\subsection{Reading the Layer from the Output}

\begin{proof}[Proof of Theorem~\ref{glob:main}]
First take $n=4q+1$. Prescribe $s=z$ and $t=c_1$.
Both optimum shores in Lemma~\ref{glob:classification} contain $z$
and exclude $c_1$. Thus the global minimum cut is also feasible for
this pair, and every minimum $s$--$t$ cut is a global minimum cut.
In either problem the value is less than $r$ exactly on the lower
layer. An optimum shore identifies the higher layer exactly when it
or its complement is $\{z\}$. The size of the returned edge set also
determines the value. None of these tests uses a graph query.

Place $z$ after all core vertices in the order of Lemma~\ref{sw:oracle}.
The new slots are fixed, so the simulation uses at most two bit queries.
Lemma~\ref{lo:counting} now gives a lower bound of
$$
 \Omega\!\left(\sqrt{(N-p+1)(p+1)}\right)=\Omega(q^{3/2}),
$$
since $N=q^2$, $p\ge q/8$, and $N-p+1\ge N/2$ for $q\ge8$.

For an arbitrary $n\ge33$, set $q=\lfloor(n-1)/4\rfloor$ and
$u=n-4q-1\in\{0,1,2,3\}$. Adjoin $u$ vertices to $A$ and complete
the enlarged clique. Only the original vertices participate in switches
or attach to $z$. Splitting the enlarged clique costs at least
$q+u-1>r$, and all whole-group cut costs are unchanged. The same
classification applies to the enlarged $A$, with the same prescribed
pair. Give the extra vertices identifiers after the core and before
$z$. They change only fixed offsets in the arrays. The graph is
connected and has
$$
 4q^2-2q+r+uq+\binom{u}{2}=\Theta(n^2)
$$
edges. Since $q=\Theta(n)$, the lower bound follows.
\end{proof}

Appendix~\ref{sec:regular} gives a variant in which all degrees are equal
and both shores of the optimum have linear size.

\section{The Multicut Lower Bound}\label{sec:lower}

One vertex of degree $\Theta(n)$ sets a threshold of order $n$ in
Section~\ref{sec:global-lower}. We now use $\ell$ such vertices, each
with a distinct demand partner, so that keeping the core together costs
$\Theta(n\ell)$. A multicut can use arbitrarily many parts. The key step
is to show that splitting either of two large sets inside the core always
admits a strict improvement.

\begin{theorem}\label{lo:main}
For all integers $n\ge68$ and $k\ge1$ there is a family
of connected $n$-vertex simple unweighted undirected graphs with $\Theta(n^2)$
edges and at most $k$ vertex-disjoint demands on which exact multicut
requires $\Omega(n^{3/2}\sqrt{\min\{k,n\}})$ bounded-error quantum queries.
The lower bound holds for the value, an optimal partition or a minimum
feasible edge-deletion set separately, even with sorted neighbor arrays
and free knowledge of all degrees and demands.
\end{theorem}

\subsection{Setting the Threshold with Demand Pairs}

Take an even integer $r\ge4$ and $1\le\ell\le r$. Put
$$
 q=4r,\qquad N=r^2,\qquad p=\ell r/2 .
$$
Let $y$ be an $r\times r$ Boolean matrix of weight $p-1$ or $p+1$.
Place $y$ in the first $r$ rows and columns of a $q\times q$ zero
matrix to obtain $x$. In the core $H_q(x)$ define
$$
 S=A\cup D,\qquad T=B\cup C.
$$
If $y$ were zero, both sets would induce complete graphs on $2q=8r$
vertices. Each one in $y$ deletes one edge inside each set and adds two
edges between them. Every vertex loses at most $r$ internal neighbors
and gains at most $r$ neighbors in the other set. The number of edges
between $S$ and $T$ is
$$
 2|y|=\ell r-2\qquad\text{or}\qquad 2|y|=\ell r+2.
 \eqtag{eq:threshold}
$$

Add $Z=\{z_1,\ldots,z_\ell\}$. Join each $z_i$ to all vertices in
$U=\{a_1,\ldots,a_r\}\subseteq S$ and introduce the demand
$\{z_i,c_i\}$ with $c_i\in T$. There are no further edges incident to
$Z$. As in Figure~\ref{fig:selector}, placing $S$ and $T$ in different
parts allows all the vertices of $Z$ to stay with $S$. If the core
stays together, every vertex of $Z$ must leave the core part.
The resulting instance has
$$
 n_0=16r+\ell,\qquad m_0=4q^2-2q+\ell r .
$$
It is connected since $0<|y|<q^2$ and each new vertex has $r$
neighbors. The demands, edge count and labeled degrees are independent
of $y$. Place the vertices of $Z$ after the core in sorted order.
All their slots are fixed, so Lemma~\ref{sw:oracle} gives a simulation
with two queries to $y$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,
 block/.style={draw=cutblue,fill=cutblue!7,rounded corners=4pt,
 minimum width=2.05cm,minimum height=1.67cm},
 point/.style={circle,inner sep=1.5pt,minimum size=6mm,draw=cutblue,fill=white},
 bundle/.style={draw=cutblue,line width=1.2pt}]
\foreach \shift/\idx in {0/0,8/1}{
 \begin{scope}[xshift=\shift cm]
 \node[block] (S) at (0,0) {};
 \node[block,fill=cutgreen!8,draw=cutgreen] (T) at (4.35,0) {};
 \node at (0,.44) {$A\cup D$}; \node at (4.35,.44) {$B\cup C$};
 \draw[bundle] (S.east)--(T.west);
 \node at (2.175,-.32) {core edges};
 \ifnum\idx=0
  \node at (2.175,1.35) {\textbf{(a)} Global minimum cut};
  \node at (2.175,.32) {$2|x|$};
  \node[point] (z) at (2.175,-1.74) {$z$};
  \node[draw=cutblue,rounded corners=2pt,fill=white,inner sep=2pt] (U) at (0,-.31) {$a_1,\ldots,a_r$};
  \draw[bundle] (U.south east)--(z.north west) node[midway,below left] {$r$ edges};
  \node at (2.175,-2.6) {$\lambda(G_x)=\min\{2|x|,r\}$};
 \else
  \node at (2.175,1.35) {\textbf{(b)} Multicut with $\ell$ demands};
  \node at (2.175,.32) {$2|y|$};
  \node[point] (z) at (2.175,-1.74) {$z_i$};
  \node[draw=cutblue,rounded corners=2pt,fill=white,inner sep=2pt] (U) at (0,-.31) {$U\subseteq A$};
  \node[point,draw=cutgreen] (c) at (4.35,-.31) {$c_i$};
  \draw[bundle] (U.south east)--(z.north west) node[midway,below left] {$r$ edges};
  \draw[cutred,dashed,thick] (z.north east)--(c.south west) node[midway,below right] {demand};
  \node at (2.175,-2.6) {$\OPT=\min\{2|y|,\ell r\}$};
 \fi
 \end{scope}}
\draw[black!25] (6.175,-2.9)--(6.175,1.65);
\end{tikzpicture}
\caption{Two ways to set a threshold. The value of $r$ is chosen separately in each panel. Solid lines represent bundles
of graph edges. In (a), isolating $z$ costs $r$. In (b), one of the
$\ell$ vertices $z_i$ is shown. They share the neighborhood $U$ and have
distinct demand partners $c_i$. The dashed line denotes a demand.
Keeping the core together forces all $\ell r$ edges incident to $Z$ to cross.
Lemmas~\ref{glob:classification} and~\ref{lo:classification} exclude
cheaper alternatives.}
\label{fig:selector}
\end{figure}

\subsection{Ruling Out Partial Splits}

\begin{lemma}\label{lo:classification}
The optimum multicut value is $\min\{2|y|,\ell r\}$.
When $|y|=p-1$, every optimum has exactly the two parts $S\cup Z$
and $T$. When $|y|=p+1$, every optimum keeps $S\cup T$ in one part
and places every vertex of $Z$ outside that part.
\end{lemma}

\begin{proof}
Fix any feasible partition. For $W\in\{S,T\}$, choose a part $P_W$
maximizing $|P_W\cap W|$, breaking ties arbitrarily, and write
$u_W=|W\setminus P_W|$. In a complete graph on $W$, every vertex
has at least $u_W$ neighbors outside its part. There would therefore
be at least $|W|u_W/2=4ru_W$ crossing edges within $W$. Every deleted
crossing edge has an endpoint among the $u_W$ vertices outside $P_W$,
and each such vertex lost at most $r$ internal edges. Hence at least
$3ru_W$ internal edges of $W$ cross the given partition.

Move every vertex of $S$ into $P_S$ and every vertex of $T$ into
$P_T$, allowing these two parts to coincide. If the move violates
a demand $\{z_i,c_i\}$, put $z_i$ in a fresh singleton. Only a moved
$c_i$ can cause a violation, so at most $u_T$ repairs are needed.
Write $u=u_S+u_T$. The move saves at least $3ru$ internal edges.
At most $ru$ edges between $S$ and $T$ can start crossing, since each
has a moved endpoint. The moved vertices of $S$ have at most $\ell u_S$
edges to $Z$, and the repairs cost at most $ru_T$ edges. The total
increase is at most $ru+\ell u_S+ru_T\le2ru$. Hence $u>0$ gives a
strict improvement.

An optimum keeps each of $S,T$ intact. With the core together all
$\ell r$ edges incident to $Z$ cross. With $S$ and $T$ apart, the
$2|y|$ edges between them cross and equality requires every $z_i$
to join $S$. Both choices are feasible. The strict inequalities
in~\eqref{eq:threshold} give the claimed classification.
\end{proof}

\subsection{Uniformity in the Demand Budget}

\begin{proof}[Proof of Theorem~\ref{lo:main}]
The value, or the size of a minimum deletion set, is $\ell r-2$ on
the lower layer and $\ell r$ on the higher layer. An optimal partition
separates $a_1$ from $c_1$ exactly on the lower layer. Thus each output
determines the layer. Since $2\le p=\ell r/2\le N/2$,
Lemma~\ref{lo:counting} and the two-query simulation give
$$
 \Omega\!\left(\sqrt{(N-p+1)(p+1)}\right)
    =\Omega(r^{3/2}\sqrt{\ell}).
$$

For any $n\ge68$ and $k\ge1$ take $r=2\lfloor n/34\rfloor$ and
$\ell=\min\{k,r\}$. Then $r\ge4$, $n/34\le r\le n/17$ and
$n_0=16r+\ell\le n$. In particular,
$$
 \ell=\min\{k,r\}\ge\min\{k,n/34\}\ge\frac{\min\{k,n\}}{34}.
$$
Once $k\ge r$, the same $r$ disjoint demands give the quadratic lower
bound for every larger budget. This is where the convention of
\emph{at most} $k$ demands enters the construction.

Add $n-n_0$ leaves adjacent to $a_1$ with no new demands. In every
optimum all leaves join the part of $a_1$, since moving any separated
leaf there would save its only edge. Conversely, every unpadded optimum
extends at the same cost. Giving the leaves the last identifiers
preserves the sorted simulation. The graph remains connected, with
$m_0+n-n_0=\Theta(n^2)$ edges. Substitution yields
$\Omega(n^{3/2}\sqrt{\min\{k,n\}})$ with an absolute constant.
\end{proof}

The multicut upper bound in~\eqref{eq:multi-upper} and
Theorem~\ref{lo:main} together prove Theorem~\ref{thm:intro-main}.

\section{Further Questions}\label{sec:discussion}

The upper and lower bounds coincide across all demand budgets. The
proofs leave open how the query cost depends on edge density and how
efficiently the algorithm can process the information it obtains.

\paragraph{Edge density.}
When is it necessary to read a constant fraction of the adjacency
arrays? For multicut the algorithm can read the entire graph when
$m\le n\sqrt{n\kappa}$, where $\kappa=\min\{k,n\}$. The lower bound uses quadratically many possible
switches. A reduction with fewer edges would need to keep enough
variable positions while still making a partial split of the core
too expensive.

\paragraph{Computation between queries.}
For global and prescribed minimum cut the explicit quotient admits
efficient classical optimization. The weighted procedure that learns
the quotient uses a state-conversion argument, which by itself gives
no comparable running-time bound. Can one list the edges within the
same query budget and with only polylogarithmic overhead in time?

\appendix
\section{Regular Graphs with Balanced Minimum Cuts}\label{sec:regular}

In Section~\ref{sec:global-lower} the high Hamming layer has an optimal
singleton cut. We can replace that singleton by a clique and keep every
degree fixed, while forcing a unique balanced optimum on each layer.

\begin{proposition}\label{glob:regular}
For every $q\ge8$ divisible by eight, there is a connected simple
unweighted family on $n=6q$ vertices, all of degree $2q-1$, for which
computing the global minimum-cut value or any optimum shore requires
$\Omega(n^{3/2})$ quantum queries. Each input has a unique minimum cut
up to complement, with shore sizes $2q$ and $4q$. The lower bound holds
with sorted neighbor arrays and free knowledge of the degree sequence.
\end{proposition}

\begin{proof}
Start with $H_q(x)$ and add a clique $Z$ of size $2q$. Set $r=q/2$ and
$p=q/4$. Choose $r$ vertices in each of $A$ and $Z$, delete a fixed
perfect matching on each selected set, and join the selected sets by a
fixed matching of $r$ edges. The selected sets have even size. Every
affected vertex loses one edge and gains one, and all vertices have
degree $2q-1$.

Consider a cut splitting a clique of order $h$ from which we deleted a
matching. If the smaller side within the clique has $u$ vertices, then
at most $u$ of the original $u(h-u)$ crossing edges were deleted.
At least
$$
 u(h-u-1)=(h-2)+(u-1)(h-2-u)\ge h-2
$$
remain, since $1\le u\le h/2$ and $h\ge8$. Thus splitting $A$ costs
at least $q-2$, and splitting $Z$ costs at least $2q-2$.
For each other clique the lower bound is $q-1$. All these
bounds exceed $r$, the cost of isolating $Z$. Thus no optimal cut
splits any group. For cuts of entire groups the table of
Lemma~\ref{sw:core} is unchanged, with a cost of $r$ added precisely
when $Z$ is opposite $A$. Under $|x|=p\pm1$, the only candidates are
$A\cup D\cup Z$ of cost $2|x|$ and $Z$ of cost $r$. Since
$2(p-1)=r-2<r<r+2=2(p+1)$, the optimum is unique, with the stated
shore sizes. Both switch types occur, all internal groups remain
connected, and the fixed matching joins $Z$ to $A$.

An optimum shore distinguishes the layers by whether it or its complement
equals $Z$. Its value distinguishes them by comparison with $r$.
Use the interleaved core labels of Lemma~\ref{sw:oracle}, putting $Z$ last.
All deleted and added edges are fixed, so only known offsets change.
Each sorted switch slot still depends on one bit. Lemmas~\ref{sw:oracle}
and~\ref{lo:counting} give $\Omega(q^{3/2})=\Omega(n^{3/2})$ queries.
\end{proof}

\clearpage
\begingroup
\small
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}